\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp Nonlocality of Supported Attachment Repair in Bispanning Graphs},pdfauthor={Robert Barritz},
 pdfkeywords={bispanning graphs, subsequence-interchange ordering, supported matching, nonlocal repair, graphic matroid}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathcal D}
\newcommand{\G}{\Gamma}
\title{Sharp Nonlocality of Supported Attachment Repair\protect\\in Bispanning Graphs}
\author{Robert Barritz}
\date{Manuscript draft 0.6 --- 10 October 2026\\{\small Editorial correction: 10 October 2026}}
\begin{document}
\maketitle
\begin{abstract}
We construct, for every rank $r\geq5$, a simple atomic 3-connected
bispanning pair with an interval-exchange-supported matching whose every
supported order fails a specified attachment query. No supported
single-cycle matching switch of size less than $r-2$ can leave this
matching. A single switch of size exactly $r-2$ reaches an explicit
target-first interval-exchange order and repairs the query. Thus the
minimum switch bottleneck is exactly $r-2$, and arbitrarily long sequences
of bounded-size supported switches cannot repair every starting matching.
The first tree is a path, the source tree has exactly four nonleaf
vertices, and the source-tree distance from the cap to the target is
always two. The proof gives a complete order grammar, two routing-forest
reductions, and a constructive sharp repair at arbitrary rank. Complete
finite banks corroborate the argument but are not its arbitrary-rank premise.
\end{abstract}

\noindent\textbf{Candidate manuscript (AIM-R v2.4.2~\cite{AIMR242}).}
The underlying theorem passed an external AI proof audit at its stated
scope. A focused adversarial AI audit of the first paper edition on
8 October 2026 accepted its mathematics with minor editorial revisions.
A final-edition AI audit on 9 October 2026 also accepted the mathematics
with minor revisions. This edition completes its definition, typesetting,
dependency-record and reading-link repairs. The theorem statements,
mathematical alternatives and proof arguments are unchanged. No qualified human-specialist assessment or formal
certification is recorded. Worldwide novelty is not cleared. No
unrestricted attachment or graphic SIBO theorem is claimed.

\section{Introduction and precise scope}

A \emph{bispanning pair} consists of two edge-disjoint spanning trees
$A,B$ on the same finite vertex set. Edges are physical labels: different
parallel edges remain different elements. Put $r=|A|=|B|$.
A \emph{source-$B$ SI word} is an ordered list
$W=((a_1,b_1),\ldots,(a_r,b_r))$ pairing each edge exactly once and such that
\begin{equation}\label{eq:si}
 B-\{b_i,\ldots,b_j\}+\{a_i,\ldots,a_j\}
 \quad\hbox{is a spanning tree for every }1\leq i\leq j\leq r.
\end{equation}
Here SI means subsequence-interchange: the exchanged subsequences are
contiguous intervals. This is Baumgart's ordering notion
\cite{Baumgart2009}, also used in the matroid proximity literature
\cite{GMOSY2025}. It is stronger than asking only for a sequence of prefix
exchanges. It is weaker than requiring every matched subset to exchange.

For a bijection $M:A\to B$, its \emph{SI bank} is the set of all SI words
with $b_i=M(a_i)$. The matching is \emph{supported} when this bank is
nonempty. Reordering may move between disconnected components of an
order graph; throughout we allow the entire bank with no such restriction.

We study a particular inherited attachment construction. For $e=uv\in A$
and an old vertex $w$, replace $e$ by $u\xi,v\xi$ in $A$ and add the
source-$B$ edge $c=w\xi$, where $\xi$ is new. In an inherited lift of $W$,
retain one half of $e$ in its old paired position, and insert the other
half paired with $c$ at one of the $r+1$ cuts in the old word. A matching
is \emph{marked for $q=(e,w)$} when some word in its full bank, some cut
and some retained half yield an SI child. Failure of this construction
from one matching does not mean that the child has no SI word.

Let $\G(A,B)$ have all supported matchings as vertices. Two matchings are
adjacent if the permutation comparing their mates has exactly one
nontrivial cycle. Its length, counted in $A$ labels, is the edge weight.
A weight-$s$ switch thus contains $s$ labels of each color, not $s$ total
physical edges. Define
\begin{equation}\label{eq:beta}
 \beta_q(M)=\min_{P:M\leadsto\operatorname{Good}_q}
                  \max_{f\in E(P)}\operatorname{weight}(f).
\end{equation}
Here $\operatorname{Good}_q$ denotes the set of supported matchings
marked for $q$. Set $\beta_q(M)=0$ when $M$ is already marked, and
set $\beta_q(M)=\infty$ if no path from $M$ to a marked matching exists.
All intermediate matchings must be supported. The orders supporting
them may be chosen freely and need not themselves lift the query.

\begin{theorem}[Sharp repair bottleneck]\label{thm:main}
For each $r\geq5$ there is a simple atomic 3-vertex-connected bispanning
pair $(A,B)$, a supported matching $M$ and a nonendpoint query $q=(e,w)$
with the following properties.
\begin{enumerate}
\item Every SI word of $M$ fails every inherited lift for $q$.
\item $M$ has no distinct supported single-cycle neighbor of weight
less than $r-2$. In particular, a path of arbitrarily many smaller
supported switches cannot leave $M$.
\item A single supported switch of weight $r-2$ reaches an explicit
target-first word. Consequently $\beta_q(M)=r-2$.
\item The minimum number of changed mates between $M$ and any matching
marked for $q$ is also $r-2$.
\end{enumerate}
Moreover $A$ is a path, $B$ has exactly four nonleaf vertices, and
$\min\{d_B(w,u),d_B(w,v)\}=2$ independently of $r$.
\end{theorem}

Baumgart's Chapter~5.3 already shows that a middle-edge split need not
preserve a displayed SI construction~\cite{Baumgart2009}. The result here
strengthens this qualitative difficulty to failure across every SI ordering
of a designated matching and an exact repair barrier growing linearly
with rank.

The distinction from ordinary basis reconfiguration is essential.
Symmetric-exchange paths of basis decompositions, including the regular
matroid results of \cite{BMS2023}, use a different state space and do not
require each intermediate matching to support all SI intervals.
Likewise the unique-exchange cyclic ordering studied in
\cite{Bingmann2016} has a different predicate. Theorem~\ref{thm:main}
concerns the geometry of supported matching repair, not an obstruction
to the existence of an SI word for the graph.

\section{A general cut test for FIRST-colored attachments}

Use zero-based token positions $0,\ldots,r-1$ in this section. Cut $c$
places the new token after precisely $c$ old tokens. Suppose the target
$e=uv$ occurs at position $p$ and has mate $b$. For an old interval $I$
write $T_I=B-B_I+A_I$.

\begin{lemma}[Literal inherited-lift test]\label{lem:cut}
For an SI parent word, an inherited $A$-target lift retaining $u\xi$
and inserting $(v\xi,w\xi)$ at cut $c$ is SI if and only if:
\begin{enumerate}
\item $u$ and $w$ lie in different components of $B-b$; and
\item for every old interval $[i,j]$ containing $p$ with
$c\leq i$ or $c\geq j+1$, the vertices $u,w$ lie in different
components of $T_{[i,j]}-e$.
\end{enumerate}
In particular, if bad intervals $[0,p]$ and $[p,r-1]$ put $u,w$
on the same shore, no cut works for that half.
\end{lemma}
\begin{proof}
The child singleton containing only the old target token is
$B-b+u\xi+w\xi$. It is a tree exactly when the first condition holds.
The singleton containing only the inserted token instead uses $v\xi$,
which is a leaf on $B$, and is automatic.

Consider any other child interval. If it contains both the target and
the inserted token, it subdivides $e$ in the corresponding old interval
tree. If it contains neither, it adds the source leaf $w\xi$ to an old
interval tree. If it contains the inserted token but not the target, it
adds the leaf $v\xi$ to an old interval tree. These cases are automatic.
In the remaining case, it contains the old target and omits the inserted
token. Its old indices form an interval $[i,j]$ with $p\in[i,j]$, and it
exists precisely when the cut is outside that block, namely
$c\leq i$ or $c\geq j+1$. Its graph is
$T_{[i,j]}-e+u\xi+w\xi$. Since $T_{[i,j]}$ is a tree containing $e$,
this is a tree exactly when $u,w$ are on opposite shores. This exhausts
the child intervals. A bad prefix excludes $c\geq p+1$ and a bad suffix
excludes $c\leq p$, which excludes every cut.
\end{proof}

The first condition can be redundant with the old target singleton in
the second list, but stating it separately specifies the forced half.
If $w$ equals an endpoint, the same argument retains physical labels
even when the cap and a half are parallel.

\begin{corollary}[Target-first access]\label{cor:first}
If an SI word begins with $e$, every old attachment vertex admits an
inherited lift of the $A$-target query. Choose the retained endpoint
opposite $w$ in $B-b$ and insert the other half immediately after the
first token.
\end{corollary}
\begin{proof}
At cut $1$, the only old interval containing the first token and omitting
the new one is its singleton. Its shore test is exactly the forced-half
condition in Lemma~\ref{lem:cut}.
\end{proof}

\section{The family and its graph class}

Let $m\geq0$, $r=m+5$, and
\[
 V_m=\{0,1,2,3,4,5,z_1,\ldots,z_m\},\qquad
 v_0=3,\quad v_i=z_i\ (1\leq i\leq m),\quad v_{m+1}=0.
\]
Give the edges the following distinct labels:
\begin{align*}
 A_m&=\{P_i=v_iv_{i+1}:0\leq i\leq m\}
                \cup\{X=13,Y=14,Z=24,T=25\},\\
 B_m&=\{S_i=2v_i:0\leq i\leq m\}
                \cup\{D=04,F=05,G=12,H=15\}.
\end{align*}
The designated matching and query are
\begin{equation}\label{eq:matching}
 M_m(P_i)=S_i,\quad M_m(X)=G,\quad M_m(Y)=D,
 \quad M_m(Z)=F,\quad M_m(T)=H;\qquad q=(T,4).
\end{equation}
Here $P_m$ denotes an edge label, not a pair of trees.

We use \emph{atomic} to mean that no proper vertex subset $U$ with
$2\leq |U|<|V_m|$ induces $2|U|-2$ edges. In a union of two trees,
the induced edge count is at most $2|U|-2$; equality says that both
induced color subgraphs are spanning trees on $U$. Thus atomicity is
equivalent to the strict bound $|E(U)|\leq2|U|-3$.

\begin{lemma}\label{lem:class}
The pair $(A_m,B_m)$ is simple, atomic and 3-vertex-connected. $A_m$ is
a path, $B_m$ has four nonleaves, and the query has source-tree distance two.
\end{lemma}
\begin{proof}
The first tree is the path $0,v_m,\ldots,3,1,4,2,5$. The second is
$4-0-5-1-2-3$ with all $z_i$ attached as leaves at $2$; its nonleaves
are $0,5,1,2$. All listed edges are distinct. The distances from $4$
to the target endpoints $5,2$ are respectively two and four.

At $m=0$ the union is $K_{3,3}$, with parts $\{0,1,2\}$ and
$\{3,4,5\}$, plus edge $12$. Deleting at most two vertices leaves
both parts nonempty and their complete bipartite graph connected.
For proper sets of sizes $2,3,4,5$, the maximum induced edge counts are
$1,3,5,7$, all at most $2|U|-3$.

Passing from $m$ to $m+1$ subdivides the $A$ edge $0v_m$ through a new
vertex and adds its $B$ edge to $2$. Its three neighbors are distinct.
For a proper set avoiding the new vertex, an old proper induced count
cannot increase; the entire old vertex set has new count $2n-3$.
For a set containing the new vertex and at least two old vertices, its
old part is proper and the net increase in induced edges is at most two:
if all three neighbors are present, the deleted old edge is also present.
The strict bound follows. Sets of two vertices have at most one edge.

For connectivity, first delete at most two old vertices, retaining the
new one. The connected old graph remains connected after the edge
subdivision; if a split endpoint was deleted, that old edge was already
absent. At least one of the three neighbors survives. If the new vertex
is deleted, at most one old vertex is also deleted. The old graph after
that deletion has no bridge, by 3-connectivity, so removing the split
edge leaves it connected. These cases prove 3-connectivity by induction.
\end{proof}

\section{The complete bank of the obstructed matching}

\begin{lemma}[Routing reduction]\label{lem:badforest}
Select any subset of tokens of $M_m$. Put
$\D=\{X,P_0,\ldots,P_m\}$ and let $k$ indicate that all of $\D$ is
selected. Let $y,z,t$ indicate selection of $Y,Z,T$. The mixed graph is
a tree if and only if neither of the conditions
\begin{equation}\label{eq:forbidden}
 (\neg k\wedge y\wedge z),\qquad(k\wedge\neg z\wedge\neg t)
\end{equation}
holds. When $t=1$ and the graph is a tree, vertices $2,4$ are on the same
shore after deleting $T$ if and only if $z\lor(y\wedge\neg k)$.
\end{lemma}
\begin{proof}
At $v_i$, choose $P_i$ when its token is selected and $S_i$ otherwise.
These $m+1$ edges form a two-root forest with roots $0,2$: following
path edges strictly increases the index, and a spoke leads to $2$.
Vertex $3$ reaches $0$ exactly when all path tokens are selected.
Contract this forest. The four remaining edge roles on
$\{0,1,2,4,5\}$ are
\[
\begin{array}{c|c}
 X&01\text{ if }k;\quad 12\text{ otherwise}\\
 Y&14\text{ if }y;\quad 04\text{ otherwise}\\
 Z&24\text{ if }z;\quad 05\text{ otherwise}\\
 T&25\text{ if }t;\quad 15\text{ otherwise}.
\end{array}
\]
In the first forbidden case $12,14,24$ is a triangle; in the second,
$01,05,15$ is a triangle. The remaining cases are trees. Explicitly,
when $k=0$, allowed $(y,z)$ are $00,10,01$, and $t$ attaches the
remaining vertex without closing a cycle. When $k=1,z=1$, the edges
$01,24$ and either $04$ or $14$ form a tree on $\{0,1,2,4\}$, and
the $T$ role attaches $5$; when $k=1,z=0$, validity requires $t=1$,
and $01,05,25$ connect $\{0,1,2,5\}$ while the $Y$ role attaches $4$.

For the shore assertion, selected $Z$ supplies $24$ directly.
Otherwise $05$ remains. If $Y$ is unselected, $04$ puts $4$ with $5$.
If $Y$ is selected, $14$ puts $4$ with $2$ when $k=0$ and with $5$
when $k=1$. This proves the formula without an interval assumption.
\end{proof}

\begin{lemma}[Exact grammar and obstruction]\label{lem:grammar}
The SI words of $M_m$ are exactly
\[
 Y\ [\D\cup\{T\}]\ Z\quad\hbox{or}\quad
 Z\ [\D\cup\{T\}]\ Y,
\]
where the bracket is any ordering with $T$ strictly between the first
and last members of $\D$. Their number is $2(m+1)(m+2)!$.
Every such word fails the query $(T,4)$ at every cut and both halves.
\end{lemma}
\begin{proof}
The interval spanning $Y,Z$ must contain all of $\D$, by the first
forbidden condition in Lemma~\ref{lem:badforest}. The span of $\D$
then omits $Y,Z$, so the second condition forces $T$ inside that span.
There are no other tokens, proving necessity. Conversely an interval
containing both outer tokens contains all of $\D$, and an interval
containing all of $\D$ contains $T$. Both forbidden conditions are
excluded. There are two outer orientations, $(m+2)!$ orders of $\D$
and $m+1$ internal slots for $T$.

The source anchor $B_m-H$ puts cap $4$ with endpoint $5$, opposite
endpoint $2$. Lemma~\ref{lem:cut} forces retention of $2\xi$.
In every grammar word the prefix ending at $T$ contains exactly one
of $Y,Z$ and not all of $\D$; the suffix beginning at $T$ has the same
property. The shore formula puts $2,4$ together in both target-deleted
trees. These two bad corners exclude all cuts for the forced half.
The other half fails the anchor. The argument quantifies over the
complete bank, not a chosen order component.
\end{proof}

\section{Exhausting every shorter matching escape}

The singleton condition $B-M(a)+a$ being a tree requires $M(a)$ to
lie on the source-tree path between the endpoints of $a$. Tracing
those paths gives the exact necessary support table
\begin{equation}\label{eq:support}
\begin{array}{c|l}
 X&G,S_0\\
 P_i\ (i<m)&S_i,S_{i+1}\\
 P_m&S_m,F,G,H\\
 Y&D,F,H\\
 Z&D,F,G,H\\
 T&G,H.
\end{array}
\end{equation}
These restrictions apply to every SI-supported matching.

\begin{lemma}\label{lem:flip}
The only SI-supported matching with mate $X\mapsto G$ is $M_m$.
\end{lemma}
\begin{proof}
The table forces $P_0\mapsto S_0$, then $P_i\mapsto S_i$ successively,
and $T\mapsto H$. The remaining possibilities are the original mates
$Y\mapsto D,Z\mapsto F$ and their interchange.
For the interchange, use the same routing forest as before. Three
non-tree conditions suffice: selecting $Y,Z$ without all of $\D$
gives triangle $124$; selecting all of $\D$ but none of $Y,Z,T$ gives
triangle $015$; selecting all of $\D$, $Y,T$ but not $Z$ gives
triangle $014$. The first forces $\D$ between $Y,Z$. The second forces
$T$ within the span of $\D$. The interval spanning $Y$ and all of $\D$
but omitting the outer $Z$ has the third failure. Thus no order supports
the interchanged matching.
\end{proof}

If $X$ changes mate, the table forces
\[
 X\mapsto S_0,\quad P_i\mapsto S_{i+1};(i<m),\quad
 P_m\mapsto F,G,\text{ or }H.
\]
The $m+1$ path rows and $X$ all change, on one comparison cycle.
Choosing $F$ or $H$ adds the original owner $Z$ or $T$, giving a cycle
of length at least $m+3$. Choosing $G$ closes a cycle of length $m+2$.
A single-cycle comparison in that case must leave $Y,D;Z,F;T,H$ fixed.
Call this sole shorter candidate $M_m^{\rm short}$.

\begin{lemma}\label{lem:short}
The matching $M_m^{\rm short}$ has no SI word.
\end{lemma}
\begin{proof}
Put $P=P_m$ and $\D'=\{X,P_0,\ldots,P_{m-1}\}$, which is nonempty
also at $m=0$. Its controlled edges form a forest rooted at $1,2$:
each path vertex uses its predecessor toward $1$ if the corresponding
token is selected, and its spoke to $2$ otherwise. Vertex $v_m$
reaches $1$ exactly when all of $\D'$ is selected.
After contraction, the $P$ role is $12$ when $P$ is absent, $02$ when
$P$ is present but some of $\D'$ is absent, and $01$ when both $P$
and all of $\D'$ are present. The $Y,Z,T$ roles remain $14/04,24/05,25/15$.

The $Y$--$Z$ interval must contain $P$, or triangle $124$ occurs.
Reversing the entire word preserves SI, so assume $Y<P<Z$.
The $P$--$Z$ interval excludes $Y$ and must contain all of $\D'$,
or its $02,04,24$ form a triangle. Hence all of $\D'$ lies between
$P,Z$. Let $L$ be its last member. The interval from $P$ to $L$ has
$01,05$ and excludes $Y,Z$, so it must contain $T$ to avoid triangle
$015$. Thus $P<T<L$. Finally the $Y$--$T$ interval contains $P,Y,T$
but neither $Z$ nor $L$. Its edges $02,05,25$ form triangle $025$,
a contradiction.
\end{proof}

\begin{proposition}[Isolation threshold]\label{prop:lower}
Every distinct supported single-cycle neighbor of $M_m$ has weight at
least $m+3$. Every distinct supported matching changes at least $m+3$
mates relative to $M_m$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:flip} forces any distinct supported matching to change
$X$, and thus all path mates. If $P_m$ takes $F$ or $H$, at least
$m+3$ rows change. If it takes $G$, leaving the other mates fixed gives
the unsupported short candidate. Any nontrivial permutation on the
remaining three rows changes at least two rows, also exceeding $m+2$.
For a single-cycle neighbor, the sole cycle of size $m+2$ has already
been excluded by Lemma~\ref{lem:short}.
\end{proof}

\section{An explicit sharp repair}

Define $M_m^+$ by
\[
 T\mapsto H,\quad Y\mapsto D,\quad P_m\mapsto F,\quad X\mapsto S_0,
 \quad Z\mapsto G,\quad P_i\mapsto S_{i+1};(i<m).
\]
Its comparison with $M_m$ is the single cycle
$(P_m,Z,X,P_0,\ldots,P_{m-1})$ of length $m+3$; $T,Y$ remain fixed.
Consider the word
\begin{equation}\label{eq:positive}
 (T,H),(P_m,F),(X,S_0),(Y,D),(Z,G),
 (P_0,S_1),\ldots,(P_{m-1},S_m).
\end{equation}
The last range is empty at $m=0$.

\begin{lemma}[Direct repair-word proof]\label{lem:positive}
Word~\eqref{eq:positive} is SI for every $m\geq0$.
\end{lemma}
\begin{proof}
Use the two-root forest for $\D'=\{X,P_0,\ldots,P_{m-1}\}$ from
Lemma~\ref{lem:short}. Let $k$ indicate selection of all of $\D'$,
and let $p,y,z,t$ indicate selection of $P_m,Y,Z,T$. After contraction
the remaining roles are
\[
\begin{array}{c|l}
 P_m &
 \begin{cases}
 05, & p=0,\\
 02, & p=1,\ k=0,\\
 01, & p=1,\ k=1,
 \end{cases}\\[1.5ex]
 Y & 14\text{ if }y=1;\quad 04\text{ otherwise},\\
 Z & 24\text{ if }z=1;\quad 12\text{ otherwise},\\
 T & 25\text{ if }t=1;\quad 15\text{ otherwise}.
\end{array}
\]
If an interval omits $P_m$ and contains $T$, it is the $T$ singleton;
the core is $05,04,12,25$, a tree. If it omits both, its core contains
$05,15$ and one of each of $04/14$ and $12/24$. All four possibilities
are trees: attach $4,2$ to the path $0-5-1$.

If the interval contains $P_m$, it cannot contain $Z$ without $Y$,
because $Y$ lies between them. Thus $(y,z)$ is $00,10$ or $11$.
For either $02$ or $01$ in the $P_m$ role, the three roles
$P_m,Y,Z$ form a tree on $\{0,1,2,4\}$ in all three cases.
The $T$ role attaches vertex $5$ at $1$ or $2$.
Every admissible interval core is a tree. Reattaching the contracted
forest proves the statement, including arbitrary subdivision length.
\end{proof}

This proof has no induction base requiring a finite SI qualification.
The earlier all-interval base certificates remain redundant checks.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the pair and matching in~\eqref{eq:matching}, with $m=r-5$.
Lemma~\ref{lem:class} proves the graph-class restrictions and fixed
distance. Lemma~\ref{lem:grammar} proves support and whole-bank failure.
Proposition~\ref{prop:lower} isolates $M_m$ in the subgraph of switches
of weight at most $m+2$. Since it is unmarked, any successful path must
use an edge of weight at least $m+3$.
Lemma~\ref{lem:positive} supplies a supported neighbor reached by one
cycle of exactly that size. Its word begins with $T$, so
Corollary~\ref{cor:first} repairs $(T,4)$, and indeed every old cap
vertex for that same target. The switch changes exactly $m+3$ mates;
the total changed-mate lower bound in Proposition~\ref{prop:lower}
therefore is sharp as well.
\end{proof}

\section{The multicycle distinction}

\begin{corollary}\label{cor:unbounded}
There is no rank-independent constant $C$ such that every supported
starting matching in the simple atomic 3-connected graphic class can
repair every attachment query through supported single-cycle moves
of weight at most $C$.
\end{corollary}
\begin{proof}
Choose $r$ with $r-2>C$ in Theorem~\ref{thm:main}. No such path can
make its first matching change, and reordering alone never repairs the query.
\end{proof}

The assertion that every comparison with a distinct supported matching
has a component of size at least $r-2$ is false. At $m=1$, the word
\[
 (X,S_0),(Z,D),(P_1,G),(Y,F),(T,H),(P_0,S_1)
\]
is SI. Its comparison with $M_1$ has disjoint cycles of sizes three and
two. It is not a single-cycle edge. Total changed-mate distance is five,
which does not contradict its lower bound four. Applying only the
three-cycle gives precisely the unsupported $M_1^{\rm short}$.
This control was discovered when verification rejected the stronger claim;
the failed claim and its record are preserved in the research provenance.

Thus total changed-mate distance, the largest component of a simultaneous
comparison and the edge weights of a supported single-cycle path are
three different quantities. No exact multicycle-path bottleneck is
claimed. The theorem does not assert that an all-width component misses
the marked set; here the displayed all-width edge reaches it.

\section{Verification, provenance and limitations}\label{sec:verification}

The arbitrary-rank theorem follows from the written forest, grammar and
support arguments above; no finite classification is load-bearing.
Complete banks for five specified family members corroborate the proof:
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$m$ & $r$ & SI words & Matchings & Orders of $M_m$ & Bottleneck\\
\midrule
0&5&46&4&4&3\\
1&6&252&5&24&4\\
2&7&1,752&5&144&5\\
3&8&14,160&5&960&6\\
4&9&129,120&5&7,200&7\\
\bottomrule
\end{tabular}
\end{center}
One implementation builds words by suffix-validating DFS and a disjoint-set
tree test; another enumerates mate permutations, filters singleton support
and tests full orders by incidence rank. They recover identical banks.
Across these graphs the records contain 145,330 SI words and 2,869,392
literal cut/half candidates. These are specified instances, not an
isomorphism census. Separately written determinant-based and physical
checks corroborate the smaller banks, attachment tests and positive words.
These finite checks support, but do not replace, the arbitrary-rank proof.

The supplement contains the source and complete reading edition, the
claim/dependency ledger, mathematical code, bank records and a focused
portable verifier. Its quick route checks identity and small independent
regressions; deeper bank replays are documented separately. Commands,
software requirements, approximate resources and the dated execution
receipts are in the supplement. The editorial correction changes no
mathematical evidence.

AI systems assisted discovery, coding, exposition and proof review.
External AI audits examined the original theorem and successive manuscript
editions. No qualified human-specialist proof assessment or proof-assistant
formalization is recorded. The base obstruction originated earlier in this
investigation; no new base-example priority is claimed. The paper-level
contribution is the arbitrary-rank family, exact whole-bank grammar,
sharp linear switch barrier and constructive repair. A bounded literature
screen on 9 October 2026 checked nearby primary sources and recent
preprints; worldwide priority is not exhaustively cleared. The assurance
record follows AIM-R v2.4.2~\cite{AIMR242}.

The revised paper and supplement are prepared for deposit at
\url{https://doi.org/10.5281/zenodo.23283968}. Original contributed material
is dedicated under CC0-1.0; linked third-party literature retains its own
rights. Questions and possible corrections may be submitted through
\href{https://tally.so/r/XxVr7O}{the research feedback form}.

Universal atomic attachment $K$, marked-component coverage and full
graphic SIBO remain open. A universal proof may select a suitable
matching globally, use unbounded coherent repairs, or bypass this
inherited-lift repair architecture. The theorem excludes the
unrestricted constant-width strategy from every supported starting
matching; it does not exclude such a strategy under additional hypotheses.

\end{document}